\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb}
\usepackage{xcolor}
\definecolor{ink}{RGB}{28,62,107}
\usepackage[colorlinks,allcolors=ink]{hyperref}
\hypersetup{pdfauthor={Luca Blanchi},pdftitle={The Maximal Order and Moments of Ordered Factorization Functions}}
\begin{document}
\title[Ordered factorization functions]{The Maximal Order and Moments of Ordered Factorization Functions}
\author{Luca Blanchi}
\date{December 11, 2026}
\thanks{Under my direction, AI systems developed the proofs and wrote and reviewed this paper. No human has reviewed the mathematics.}
\begin{abstract}
Let $g(n)$ count ordered factorizations of $n$ into integers greater than one, and let $h(n)$ count ordered factorizations into primes. For $u=g$ or $h$, let $s$ be the solution of $\zeta(s)=2$ or $P(s)=1$, respectively, where $P$ is the prime zeta function. We show that $s\log x-\log\max_{n\le x}u(n)$ is asymptotic to $C_u(\log x)^{1/s}/\log\log x$ and evaluate both constants in terms of the Riemann zeta function and the prime zeta function. This answers questions of Deléglise, Hernane and Nicolas for $g$ and of Hernane for $h$. For each fixed $b>1/s$ with $b\ne 1$, we also determine the second term in $\log\sum_{n\le x}u(n)^b$. Its coefficient is given by an integral involving Poisson mass functions.
\end{abstract}
\maketitle

\section{Introduction}

For \(n \geq 2\), let \(g(n)\) be the number of ordered factorizations of \(n\) into integers greater than one, and let
\[
  h(n) = \frac{\Omega(n)!}{\prod_{p}v_{p}(n)!}
\]
be the corresponding number when the factors must be prime. Here \(v_{p}(n)\) denotes the exponent of \(p\) in \(n\) and \(\Omega(n) = \sum_{p}v_{p}(n)\). We put \(g(1) = h(1) = 1\). Write \(P(s) = \sum_{p}p^{- s}\) for the prime zeta function, and let \(\rho\) and \(\sigma\) be the unique real solutions in \((1,\infty)\) of \(\zeta(\rho) = 2\) and \(P(\sigma) = 1\), respectively. Both lie in \((1,2)\), since \(P(2) < \zeta(2) - 1 < 1\) and both series diverge as \(s \downarrow 1\).

Following earlier work of Hille, Erdős, Evans, and Klazar and Luca \cite{ref4}, Deléglise, Hernane and Nicolas \cite[Theorem 3]{ref1} obtained positive constants \(c_{1},c_{2}\) such that
\[
  c_{1}\frac{\left( \log x \right)^{1/\rho}}{\log\log x} \leq \rho\log x - \log\max\limits_{n \leq x}g(n) \leq c_{2}\frac{\left( \log x \right)^{1/\rho}}{\log\log x}\tag{1}
\]
for sufficiently large \(x\). Deléglise, Hernane and Nicolas \cite[§6, Problem 2, published version]{ref1} ask whether the normalized second term converges along the record values of \(g\). Lebowitz-Lockard states the conjecture for the maximum over all \(n \leq x\) \cite[p.~584]{ref5}. For ordered factorizations into primes, Hernane and Nicolas \cite{ref3} established analogous bounds with \(\sigma\) in place of \(\rho\); the corresponding question for the record values of \(h\) appears in Hernane's thesis \cite[§2.7, Problem 1, (2.7.130)]{ref2}.
Lebowitz-Lockard \cite[Theorems 1.2--1.3 and §8]{ref5} also bounded the moments of both functions. For \(u=g\) or \(h\), write \(s=\rho\) or \(\sigma\), respectively. For \(b>1\), his bounds give the order of magnitude of the difference between \(\log\sum_{n\le x}u(n)^b\) and \(bs\log x\). For \(1/s<b<1\), the ratio of the upper bound to the lower bound for this difference is of order \((\log\log x)^2\).

For \(s > 1\) and \(x > e\), set
\[
  T_{s}(x) = \frac{\left( \log x \right)^{1/s}}{\log\log x}.
\]

\noindent\textbf{Theorem 1.} As \(x \rightarrow \infty\),
\[
  \begin{aligned}
\log\max\limits_{n \leq x}g(n) & = \rho\log x - \left( C_{g} + o(1) \right)T_{\rho}(x), \\
\log\max\limits_{n \leq x}h(n) & = \sigma\log x - \left( C_{h} + o(1) \right)T_{\sigma}(x),
\end{aligned}
\]
where
\[
  \begin{aligned}
C_{g} & = - \frac{\rho^{2}\zeta(1/\rho)}{\left( - \zeta'(\rho)/2 \right)^{1/\rho}} \approx 5.768107664, \\
C_{h} & = - \frac{\sigma^{2}\zeta(1/\sigma)}{\left( - P'(\sigma) \right)^{1/\sigma}} \approx 3.899861775.
\end{aligned}
\]

In particular, the second formula gives the asymptotic asked for in Hernane's thesis along the \(h\)-champions, i.e. integers \(N\) for which \(h(n) < h(N)\) for every \(n < N\).

The same argument determines the moment constants. For \(0 < b < \infty\) we use \(\left\| u \right\|_{b} = \left( \sum_{j}|u(j)|^{b} \right)^{1/b}\), also when \(b < 1\), and write \(\left\| u \right\|_{\infty} = \sup\limits_{j}|u(j)|\). Let \(\pi_{\lambda}\) be the Poisson probability mass function of mean \(\lambda\) and put
\[
  D_{b}(s) = - \int_{0}^{\infty}\log\left\| \pi_{\lambda} \right\|_{b}\,\frac{d\lambda}{\lambda^{1 + 1/s}}\quad(b > 1/s).\tag{2}
\]
The integral converges for the stated range, including \(b = \infty\), as shown below.

\noindent\textbf{Theorem 2.} Put \(\mu_{g} = - \zeta'(\rho)/2\) and \(\mu_{h} = - P'(\sigma)\). For every fixed finite \(b > 1/\rho\),
\[
  \log\sum_{n \leq x}g(n)^{b} = b\rho\log x - \left( \frac{bD_{b}(\rho)}{\mu_{g}^{1/\rho}} + o(1) \right)T_{\rho}(x).
\]
For every fixed finite \(b > 1/\sigma\),
\[
  \log\sum_{n \leq x}h(n)^{b} = b\sigma\log x - \left( \frac{bD_{b}(\sigma)}{\mu_{h}^{1/\sigma}} + o(1) \right)T_{\sigma}(x).
\]

The coefficient \(D_{b}(s)\) is positive for \(b > 1\), negative for \(b < 1\), and zero for \(b = 1\). The first moments (\(b = 1\)) are classical; their inclusion here is only for uniformity. The new moment assertions concern \(b \neq 1\).

The idea of the proof is to replace the factorization counts by probability mass functions whose prime valuations are independent. The leading correction term comes from primes of size comparable to \(\left( \log x \right)^{1/s}\). Changing the exponent of \(2\) imposes the constraint \(n \leq x\) at a cost of \(o\left( T_{s}(x) \right)\) on the logarithmic scale.

\section{Product distributions}

For an integer \(k \geq 1\) and \(s > 1\), consider two probability mass functions on the positive integers. Let \(Q_{k,s}^{g}\) be the law of the product of \(k\) independent integers with common mass function \(n^{- s}/\zeta(s)\). Let \(Q_{k,s}^{h}\) be the law of \(\prod_{p}p^{Y_{p}}\), where the \(Y_{p}\) are independent Poisson variables of means \(kp^{- s}\). The latter product is almost surely finite since \(\sum_{p}kp^{- s} < \infty\). The Euler product for \(\zeta(s)\) gives
\[
  \begin{aligned}
Q_{k,s}^{g}(n) & = \zeta(s)^{- k}n^{- s}\prod_{p}\binom{k + v_{p}(n) - 1}{v_{p}(n)},\quad\mathrm{(3)} \\
Q_{k,s}^{h}(n) & = e^{- kP(s)}n^{- s}\prod_{p}\frac{k^{v_{p}(n)}}{v_{p}(n)!}.\quad\mathrm{(4)}
\end{aligned}
\]
For \(k = 0\) take both distributions to be the unit mass at \(1\).

The identity \(g(n) = \tfrac{1}{2}\sum_{k \geq 0}2^{- k}\tau_{k}(n)\), where \(\tau_{k}\) is the \(k\)-fold divisor function, is \cite[(1.4)]{ref1} in the preprint version (arXiv:math/0702222). It yields
\[
  g(n) = \frac{n^\rho}{2}\sum_{k \geq 0}Q_{k,\rho}^{g}(n).\tag{5}
\]
For \(h\), if \(m = \Omega(n)\), then
\[
  n^{\sigma}Q_{k,\sigma}^{h}(n) = e^{- k}\frac{k^{m}}{m!}h(n).\tag{6}
\]
Thus \(n^{\sigma}Q_{k,\sigma}^{h}(n) \leq h(n)\) for every \(k\), and taking \(k = m\) recovers \(h(n)\) to within a factor \(O\left( \sqrt{m + 1} \right)\) by Stirling's formula.

We use a single notation for these two cases in the proof. Let \(u = g\) or \(h\), put \(s_{0} = \rho\) or \(\sigma\) respectively, and write
\[
  A(s) = \begin{cases}
\log\zeta(s), & u = g, \\
P(s), & u = h,
\end{cases}\quad\mu = - A'\left( s_{0} \right) > 0.
\]
Suppress the superscript on \(Q_{k,s}^{u}\). Equations (5) and (6) give, with an absolute constant \(C\),
\[
  \frac{1}{2}n^{s_{0}}Q_{k,s_{0}}(n) \leq u(n) \leq C\sum_{j \geq 0}\sqrt{j + 1}\, n^{s_{0}}Q_{j,s_{0}}(n)\quad(k \geq 0).\tag{7}
\]
The particular polynomial factor in the upper bound will not affect the asymptotics. From (3)--(4) we also have the change of parameter identity
\[
  n^{s_{0}}Q_{k,s_{0}}(n) = e^{k\left( A(s) - A\left( s_{0} \right) \right)}n^{s}Q_{k,s}(n).\tag{8}
\]

We next establish the estimates for the prime coordinates that are needed to deal with the product distribution and the constraint on \(n\).

\noindent\textbf{Lemma 1.} Fix \(1 < s < 2\) and \(0 < b \leq \infty\) with \(bs > 1\) (with the usual interpretation at \(b = \infty\)). Let \(r = r_{k,p}\) be either the Poisson mass function of mean \(\lambda = kp^{- s}\), or the negative binomial mass function
\[
  r(j) = \binom{k + j - 1}{j}(1 - q)^{k}q^{j},\quad q = p^{- s},\quad\lambda = kq.
\]
The mean \(m\) is \(\lambda\) in the Poisson case and \(\lambda/(1-q)\) in the negative binomial case. Uniformly in \(k \geq 1\) and \(p\),
\[
  |\log\left\| r \right\|_{b}|\underset{b,s}{\ll}\begin{cases}
\lambda^{\min(1,b)}, & 0 < \lambda \leq 1, \\
1 + \log\lambda, & \lambda \geq 1,
\end{cases}\tag{9}
\]
where \(\min(1,\infty) = 1\). For finite \(b\), let \(V\) have mass function \(r(j)^{b}/\sum_{i}r(i)^{b}\). Then
\[
  \mathbb{E}|V - m|\underset{b,s}{\ll}\begin{cases}
\lambda^{\min(1,b)}, & 0 < \lambda \leq 1, \\
\sqrt{\lambda}, & \lambda \geq 1.
\end{cases}\tag{10}
\]
For \(b = \infty\), the same estimate holds when \(V\) is a mode of \(r\).

\emph{Proof.} For \(\lambda \leq 1\), \(r(0) = 1 + O_{s}(\lambda)\) is bounded away from zero, and \(r(1)\underset{s}{\ll}\lambda\). For \(j \geq 1\), the successive probability ratio is \(\lambda/(j + 1)\) in the Poisson case and \((\lambda + qj)/(j + 1)\) in the negative binomial case. Both are bounded by a fixed constant less than one, since \(q \leq 2^{- s}\). Consequently
\[
  \sum_{j \geq 1}(j + 1)r(j)^{b}\underset{b,s}{\ll}\lambda^{b}
\]
for finite \(b\), which proves both estimates as \(m\underset{s}{\ll}\lambda\). The mode can be taken to be zero for \(\lambda \leq 1\) (including the possible tie).

For \(\lambda \geq 1\), both distributions satisfy the uniform bound
\[
  r(j)\underset{s}{\ll}\lambda^{- 1/2}\exp\left( - c_{s}\min\left\{ \frac{(j - m)^{2}}{\lambda},\,|j - m| \right\} \right).\tag{11}
\]
Here is a derivation. The centered log moment generating function is \(O_{s}\left( \lambda t^{2} \right)\) for \(|t| \leq t_{0}(s)\): this follows by differentiating \(\lambda\left( e^{t} - 1 \right)\) or \(k\log\left( (1 - q)/\left( 1 - qe^{t} \right) \right)\) twice. Chernoff's inequality therefore gives the exponential factor in (11) as a tail bound. A uniform bound \(\sup\limits_{j}r(j)\underset{s}{\ll}\lambda^{- 1/2}\) follows from Fourier inversion: the characteristic functions have moduli \(e^{- \lambda\left( 1 - \cos t \right)}\) and
\[
  \left( 1 + \frac{2q\left( 1 - \cos t \right)}{(1 - q)^{2}} \right)^{- k/2},
\]
respectively, both bounded by \(\exp\left( - c_{s}\lambda t^{2} \right)\) on \(\lbrack - \pi,\pi\rbrack\). Split the variable into the sum of two independent variables with comparable parameters (split \(k\) into its two integer halves in the negative binomial case). In the convolution at \(j\), at least one summand differs from its mean by at least \(|j - m|/2\). Apply the tail bound to that summand and the supremum bound to the other, proving (11). The negative binomial case \(k = 1\) cannot have \(\lambda \geq 1\).

The variance is \(\underset{s}{\asymp}\lambda\), so Chebyshev's inequality gives an interval of length \(O_{s}\left( \sqrt{\lambda} \right)\) about \(m\) carrying at least half the mass. For \(b \geq 1\), convexity on that interval gives a lower bound for \(\sum_{j}r(j)^{b}\); for \(b < 1\), use \(\sup\limits_{j}r(j)\underset{s}{\ll}\lambda^{- 1/2}\) and \(\sum_{j}r(j) = 1\). Combining these lower bounds with (11) yields
\[
  \sum_{j}r(j)^{b}\underset{b,s}{\asymp}\lambda^{(1 - b)/2},\quad\sum_{j}|j - m|r(j)^{b}\underset{b,s}{\ll}\lambda^{(2 - b)/2}.
\]
This proves the assertions for finite \(b\). For \(b = \infty\) the peak bound and Chebyshev give \(\sup r\underset{s}{\asymp}\lambda^{- 1/2}\), while the successive probability ratios show that a mode differs from the mean by \(O_{s}(1)\). \qed

\noindent\textbf{Lemma 2.} For either product distribution, fixed \(1 < s < 2\) and \(1/s < b \leq \infty\),
\[
  \log\left\| Q_{k,s} \right\|_{b} = - \left( D_{b}(s) + o(1) \right)\frac{k^{1/s}}{\log k}\quad(k \rightarrow \infty).\tag{12}
\]
In addition, under the probability mass function proportional to \(Q_{k,s}(n)^{b}\) for finite \(b\), or at a coordinatewise mode for \(b = \infty\),
\[
  \mathbb{E}\sum_{p}|v_{p}(n) - m_{p}|\log p\underset{b,s}{\ll}k^{1/s},\tag{13}
\]
where \(m_{p}\) is the original mean of the \(p\)-coordinate.

\emph{Proof.} Independence gives
\[
  - \log\left\| Q_{k,s} \right\|_{b} = - \sum_{p}\log\left\| r_{k,p} \right\|_{b}.\tag{14}
\]
For finite \(b\), this follows first for products over finitely many primes, then by taking limits; the tail product converges by (9) and \(s\min(1,b) > 1\). Equivalently, one can sum over integers supported on the first finitely many primes, keeping the zero-coordinate probabilities at the remaining primes. For \(b = \infty\), only finitely many coordinates have a nonzero mode, so the product of the peaks is attained.

Set \(y = k^{1/s}\). On \(\varepsilon y \leq p \leq Ry\) with \(0 < \varepsilon < 1 < R\) fixed, the negative binomial masses converge uniformly to Poisson masses of mean \(kp^{- s}\) as \(k \rightarrow \infty\). This holds also for their \(\ell^{b}\) norms: the successive ratios give uniformly geometric tails beyond a sufficiently large index, and each of the finitely many remaining terms converges uniformly. For the Poisson case no approximation is needed. Write \(F_{b}(\lambda) = - \log\left\| \pi_{\lambda} \right\|_{b}\). The prime number theorem now gives
\[
  \frac{\log y}{y}\sum_{\varepsilon y \leq p \leq Ry} - \log\left\| r_{k,p} \right\|_{b} \rightarrow \int_{\varepsilon}^{R}F_{b}\left( t^{- s} \right)\, dt.
\]
By (9), the large-prime tail is bounded in absolute value by
\[
  O_{b,s}\left( k^{\eta}\sum_{p > Ry}p^{- s\eta} \right)\underset{b,s}{\ll}R^{1 - s\eta}\frac{y}{\log y},\quad\eta = \min(1,b).
\]
For \(p < \varepsilon y\), the summand is \(O_{b,s}\left( 1 + \log(y/p) \right)\). The primes \(p \leq \sqrt{y}\) contribute \(O\left( \sqrt{y}\log y \right) = o\left( y/\log y \right)\); partial summation using \(\pi(t) \ll t/\log t\) on the remaining interval gives \(O_{b,s}\left( \varepsilon\left( 1 + |\log\varepsilon| \right)y/\log y \right)\). The same bounds ensure convergence of the defining integral. Letting \(\varepsilon \downarrow 0\) and \(R \rightarrow \infty\), and substituting \(\lambda = t^{- s}\), we obtain (12); indeed \(\log y = \left( \log k \right)/s\) and \(dt = - s^{- 1}\lambda^{- 1 - 1/s}d\lambda\).

For finite \(b\), the normalized powers of the masses are again a product distribution. To see that it is supported on finite prime products, use the small-parameter estimate in the proof of Lemma~1, which bounds the sum of the probabilities of nonzero coordinates. For the deviation estimate, apply (10) and sum with weight \(\log p\). The two parts of the sum are bounded by
\[
  \sqrt{k}\sum_{p \leq y}p^{- s/2}\log p\quad\mathrm{\text{and}}\quad k^{\eta}\sum_{p > y}p^{- s\eta}\log p.
\]
Both are \(O_{b,s}(y)\) by partial summation using \(\sum_{p \leq t}\log p \ll t\), since \(s/2 < 1 < s\eta\). This also proves the assertion for coordinatewise modes. \qed

\section{Passage to the size constraint}

We prove both theorems together, allowing \(1/s_{0} < b \leq \infty\). Set \(L = \log x\), \(a = 1/s_{0}\) and \(U_{b}(x) = \left\| {u\mathbf{1}_{n \leq x}} \right\|_{b}\). We shall show that
\[
  \log U_{b}(x) = s_{0}L - \left( \frac{D_{b}\left( s_{0} \right)}{\mu^{a}} + o(1) \right)\frac{L^{a}}{\log L}.\tag{15}
\]
All parameters other than \(x\) are fixed.

\emph{Upper bound.} Let \(r = \min(1,b)\), with \(r = 1\) for \(b = \infty\). For nonnegative sequences \(w_{j}\), the triangle inequality if \(b \geq 1\), and subadditivity of the \(b\)-th power otherwise, give
\[
  \left\| {\sum_{j}w_{j}} \right\|_{b}^{r} \leq \sum_{j}\left\| w_{j} \right\|_{b}^{r}.
\]
Use the upper bound in (7). For \(k\) in the interval
\[
  (1 - \varepsilon)L/\mu \leq k \leq (1 + \varepsilon)L/\mu,
\]
we bound \(\left\| {n^{s_{0}}Q_{k,s_{0}}(n)\mathbf{1}_{n \leq x}} \right\|_{b}\) by \(x^{s_{0}}\left\| Q_{k,s_{0}} \right\|_{b}\) and apply Lemma~2. There are \(O(L)\) terms, and the polynomial factors in (7) contribute \(O\left( \log L \right)\) to the logarithm of their norm bound. Uniformly on the interval, \(k^{a}/\log k = \left( 1 + O(\varepsilon) + o(1) \right)\mu^{- a}L^{a}/\log L\).

For the remaining \(k\), use (8) with \(s = s_{0} - \delta\) below the interval and \(s = s_{0} + \delta\) above it. Here \(\delta > 0\) is sufficiently small depending on \(\varepsilon\), and chosen so that \(1 < s < 2\) and \(bs > 1\). Taylor's formula and \(A'\left( s_{0} \right) = - \mu\) give
\[
  \left( s - s_{0} \right)L + k\left( A(s) - A\left( s_{0} \right) \right) \leq - c_{\varepsilon}(L + k)
\]
with \(c_{\varepsilon} > 0\) on the corresponding range. Thus
\[
  \left\| {n^{s_{0}}Q_{k,s_{0}}(n)\mathbf{1}_{n \leq x}} \right\|_{b} \leq x^{s_{0}}e^{- c_{\varepsilon}(L + k)}\left\| Q_{k,s} \right\|_{b}.
\]
By (12), \(\log\left\| Q_{k,s} \right\|_{b} = o(k)\); for bounded \(k\) the norms are finite by (9). Summing the resulting geometric bound, including the polynomial factors, shows that the contribution of the remaining \(k\) is \(O\left( x^{s_{0}}e^{- c'_{\varepsilon}L} \right)\) to the norm. This is negligible. Taking \(\varepsilon \downarrow 0\) gives the upper bound in (15), irrespective of the sign of \(D_{b}\left( s_{0} \right)\). \qed

\emph{Lower bound.} Choose \(k = \lfloor L/\mu\rfloor\) and write \(Q = Q_{k,s_{0}}\). In the original product distribution the means \(m_{p}\) satisfy \(\sum_{p}m_{p}\log p = \mu k\), with \(m_{2} \asymp k\). For finite \(b\), put \(Z = \sum_{n}Q(n)^{b}\) and consider the probability measure with masses \(Q(n)^{b}/Z\). By (13) and Markov's inequality, there is a constant \(B\) such that the set
\[
  E = \left\{ n:\:\sum_{p}|v_{p}(n) - m_{p}|\log p \leq Bk^{a} \right\}
\]
carries at least half of this measure. In particular, for \(n \in E\),
\[
  |\log n - L| \ll k^{a},\quad|v_{2}(n) - m_{2}| \ll k^{a}.
\]
For each such \(n\), write \(n = 2^{j}v\) with \(v\) odd and replace \(j\) by
\[
  j' = \left\lfloor \frac{L - \log v}{\log 2} \right\rfloor.
\]
Since \(j \asymp k\) and \(|j' - j| \ll k^{a} = o(k)\), this is a nonnegative integer for large \(x\). The resulting \(n' = 2^{j'}v\) satisfies \(x/2 < n' \leq x\), and both exponents are within \(O\left( k^{a} \right)\) of \(m_{2}\).

The change in probability is confined to the \(2\)-coordinate. The ratios of successive masses at that coordinate are \(kp^{- s_{0}}/(j + 1)\) in the Poisson case and \(p^{- s_{0}}(k + j)/(j + 1)\) in the negative binomial case, with \(p = 2\). For all indices within \(O\left( k^{a} \right)\) of the mean, the logarithms of these ratios are \(O\left( k^{a - 1} + k^{- 1} \right)\). Therefore, uniformly for \(n \in E\),
\[
  Q(n') \geq Q(n)\exp\left( - O\left( k^{2a - 1} + 1 \right) \right).\tag{16}
\]
Every image has at most \(O\left( k^{a} + 1 \right)\) preimages in \(E\), since the odd part is unchanged and \(j\) is restricted to an interval of length \(O\left( k^{a} \right)\). Summing (16) to the power \(b\) gives
\[
  \sum_{x/2 < n' \leq x}Q(n')^{b} \geq Z\exp\left( - O_{b,s_{0}}\left( k^{2a - 1} + \log k + 1 \right) \right).
\]
For \(b = \infty\), take \(n\) to be a coordinatewise mode. The same deviation bound (13) holds, so a single application of the construction and (16) gives the corresponding supremum bound. In either case,
\[
  \log\left\| {Q\mathbf{1}_{x/2 < n \leq x}} \right\|_{b} \geq \log\left\| Q \right\|_{b} - O_{b,s_{0}}\left( k^{2a - 1} + \log k + 1 \right).
\]
As \(a < 1\), the error is \(o\left( k^{a}/\log k \right)\). The lower inequality of (7) on \(x/2 < n \leq x\) and (12) now yield the lower bound in (15). \qed

Equation (15) for finite \(b\) is Theorem~2. For \(b = \infty\) it remains only to evaluate the integral (2). A mode of the Poisson distribution is \(\lfloor\lambda\rfloor\), so
\[
  F_{\infty}(\lambda) = \lambda - \lfloor\lambda\rfloor\log\lambda + \log\left( \lfloor\lambda\rfloor! \right).
\]
This is continuous, with derivative \(\left\{ \lambda \right\}/\lambda\) off the integers. Writing \(a = 1/s\), integration by parts is justified by \(F_{\infty}(\lambda) = \lambda\) near zero and \(F_{\infty}(\lambda) = O\left( 1 + \log\lambda \right)\) at infinity. It gives
\[
  D_{\infty}(s) = \frac{1}{a}\int_{0}^{\infty}\left\{ \lambda \right\}\lambda^{- 1 - a}\, d\lambda = - \frac{\zeta(a)}{a^{2}}.
\]
The last equality follows from the continuation formula
\[
  \zeta(a) = \frac{a}{a - 1} - a\int_{1}^{\infty}\left\{ t \right\} t^{- 1 - a}\, dt\quad(0 < a < 1),
\]
and evaluation of the integral on \((0,1)\). Substitution in (15) proves Theorem~1.

\end{document}